\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{mapsto}{007C}
\fi
\usepackage[a4paper,margin=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{12485B}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Xuyang Peng},
  pdftitle={Double Fixed Points and Uniform Universal Generators},
  pdfkeywords={lambda calculus, fixed-point combinators, Statman's conjecture,
    uniform universal generators, combinatory logic, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\beq}{=_{\beta}}
\newcommand{\bne}{\ne_{\beta}}
\newcommand{\red}{\twoheadrightarrow}
\newcommand{\hred}{\twoheadrightarrow_{\mathrm h}}
\newcommand{\hs}{\to_{\mathrm h}}
\newcommand{\parr}{\Rightarrow}
\newcommand{\bt}{\operatorname{BT}}
\newcommand{\FV}{\operatorname{FV}}
\newcommand{\alphS}{\mathsf{s}}
\newcommand{\alphK}{\mathsf{k}}
\newcommand{\alphA}{\mathsf{a}}
\newcommand{\Push}{\mathsf{push}}
\newcommand{\Merge}{\mathsf{merge}}
\newcommand{\Eval}{\mathsf{eval}}
\newcommand{\Inc}{\mathsf{inc}}
\newcommand{\code}[1]{\ulcorner #1\urcorner}
\newcommand{\SK}{\mathsf{SK}}
\newcommand{\tm}[1]{\texttt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{Double Fixed Points and\\ Uniform Universal Generators}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove Statman's conjecture that no untyped $\lambda$-term $Y$
satisfies $\delta Y\beq Y\beq Y\delta$, where $\delta=\lambda u f.f(uf)$.
For every closed weak fixed-point combinator, no positive right
iterate under $\delta$ is $\beta$-convertible to a positive left iterate.
Starting from any one fixed-point combinator, distinct sequences
of B\"ohm and Scott generators give distinct $\beta$-classes, proving
Conjecture~66 of Endrullis, Hendriks, Klop and Polonsky.
We treat paths of arbitrary arity by tracking the arguments of
head steps that survive a finite reduction.

We also answer Statman's question on uniform universal generators.
A closed term $M$ with one $\beta$-redex satisfies
$M\red_\beta(\lambda z.M)N\to_\beta M$ for every closed $N$.
Every $\beta$-reduct returns to $M$. This gives uniform generation
for both $\beta$ and $\beta\eta$. In weak
combinatory logic over $S,K$, with or without $I$, no fixed context
works. For another recurrent generator $M'$, every $A$ with
$M'\red_\beta(\lambda z.M')A$ is a closed fixed-point combinator.
We can prescribe the intersection of this set with a fixed orbit
by a $\lambda$-program. The fixed-point, uniform generation
and orbit theorems are formalized in Lean~4.
\end{abstract}

\section{Introduction}

Two questions of Statman concern what a finite term can do with
its own recursive calls. Can a fixed-point combinator reproduce
itself when given a particular argument? Can a term produce every
closed term at one prescribed position? The first question concerns
conversion, the second directed reduction. Both lead us to examine
what becomes of a head computation when we first perform an
arbitrary finite reduction.

\paragraph{Double fixed points.}
We use finite untyped $\lambda$-terms up to renaming of bound
variables. Application associates to the left. Write $\red$ for
zero or more $\beta$-steps, including steps under abstractions,
and $\beq$ for $\beta$-conversion. Set
\[
 I=\lambda a.a,\qquad K=\lambda a b.a,\qquad
 S=\lambda a b c.a c(b c),\qquad \delta=\lambda u f.f(u f).
\]
A \emph{fixed-point combinator} (fpc) is a term $Y$ such that
$Yx\beq x(Yx)$ for fresh $x$. Equivalently, $\delta Y\beq Y$.
Indeed, by confluence $Yx$ must reduce to $xU$ for some $U$.
Since $x$ is fresh, a head reduction must first expose an abstraction
in $Y$. Thus $Y\beq\lambda x.Yx$ by
$\beta$ alone, and we may abstract the defining equation.
The converse follows by application to $x$.

Since $Y\delta\beq\delta(Y\delta)$, right application of $\delta$
produces another fpc. Statman asked whether it can give back $Y$
itself \cite{RTA52}. The question there uses $SI\red\delta$.
A closed term $W$ with B\"ohm tree $\lambda x.x^\omega$, where
$x^\omega=x(x(\cdots))$, is called a \emph{weak fpc}. Write
$L(W)=\delta W$, $R(W)=W\delta$ and $x^s A=x(x(\cdots(xA)))$
with $s$ occurrences of $x$.

\begin{theorem}[Double fixed points]\label{thm:statman}
For every weak fpc $W$, all $r,s\ge1$ and fresh $x$,
\[
 (R^r W)x\bne x^s(Wx),\qquad R^r W\bne L^s W .
\]
For every fpc $Y$, including an open one, the terms $R^iY$,
$i\ge0$, are pairwise $\beta$-inequivalent. In particular, no term
satisfies $\delta Y\beq Y\beq Y\delta$.
\end{theorem}

The RTA list~\cite{RTA52} credits Intrigila~\cite{Intrigila}
with a solution.
Endrullis, Hendriks, Klop and Polonsky identified a gap at weight
one in the induction \cite[Section~6]{Clocked}. See also
\cite[Section~6.2]{Satellite} and the approach by reduction
extension in \cite[Section~6]{MPSS}. For Curry's fpc the right
iterates form the B\"ohm sequence, whose distinctness was proved
in \cite[Section~3]{Bohm}.

\paragraph{Mixed sequences.}
We write $A\,B^{\sim k}$ for $A$ applied successively to $k$ copies
of $B$. The following theorem answers a question that includes
Statman's as its shortest instance.

\begin{theorem}[{\cite[Conjecture~66]{Clocked}}]\label{thm:ehkp}
Fix any fpc $Y$. Starting from $Y$, apply a finite sequence of the
operations
\[
       X\longmapsto X\delta,\qquad
       X\longmapsto X(SS)S^{\sim k}I\quad(k\ge0).
\]
Distinct sequences, including the empty sequence, give pairwise
$\beta$-inequivalent terms.
\end{theorem}

For the second family alone and Curry's starting point, this is
\cite[Proposition~7.3]{Bohm}. It matters that we fix the starting
point. Polonsky
\cite[Proposition~3.5]{Polonsky} showed that every nonempty
generating vector identifies some pair of different fpcs. We prove a result
for arbitrary arities which also restricts how images of \emph{different}
weak fpcs can meet (Theorem~\ref{thm:paths}).

\paragraph{Uniform universal generation.}
A term $M$ is a \emph{uniform universal generator} if some fixed
one-hole context $C\ne\Box$ satisfies $M\red C[N]$ for every closed
term $N$. Here $N$ is the prescribed syntax and may itself contain
redexes. Statman's problem \cite{Statman93,TLCA} asks about the two
usual reductions of the $\lambda$-calculus and about weak reduction
in combinatory logic. Call $M$ \emph{recurrent} for a reduction if
each of its reducts reduces back to $M$ \cite[Section~6.1]{Satellite}.

\begin{theorem}[Uniform generation]\label{thm:uniform}
There is a recurrent closed $\lambda$-term $M$ with exactly one
$\beta$-redex such that for every closed $\lambda$-term $N$,
\[
                 M\red_\beta(\lambda z.M)N\to_\beta M .
\]
Thus uniform universal generators exist for both $\beta$- and
$\beta\eta$-reduction. In weak combinatory logic on $S,K$, with or
without primitive $I$, there is no uniform universal generator.
\end{theorem}

Recurrence here is for $\beta$-reduction. In particular, every
$\beta$-reduct still generates every $N$ in the very same context.
For weak combinatory logic, the impossibility for contexts of the
form $P\,\Box$ with fixed left operand $P$ was known. The
arbitrary-context question is RTA Problem~54 \cite{RTA54,TLCA}.

\paragraph{Proofs.}
A head step consumes an argument and leaves a stack of others.
A single contraction can remove steps in infinitely many future
unfoldings. For the fixed-point problems we label the steps and show
that sufficiently high ranks survive, with the entire stack preserved
up to conversion. We then follow the recursive argument to find
high-rank steps with an almost maximal number of trailing generators.
A putative equality forces a longer stack of generators at an earlier
unfolding.

The proofs of Theorem~\ref{thm:uniform} in
Sections~\ref{sec:lambda} and~\ref{sec:cl} use no fixed-point
separation results. In the $\lambda$-calculus we arrange for
an argument and a recursive call to be reduced independently on the
two sides of an erasing redex. In weak combinatory logic we record
the head steps that consume arguments capable of producing a given
marker. Two projections of the same computation give incompatible
counts of these steps.

The two problems meet in Theorem~\ref{thm:orbit}. One generator
emits only fpcs. Their $\beta$-classes split into two disjoint
families. Common predecessors of a fixed orbit faithfully encode
all closed terms. A program selects exactly which members of
the orbit form the other family.

The Lean~4 development is available at\\
{\small\url{https://github.com/Galuisss/double-fixed-points-and-uniform-universal-generators}}.

\section{Paths of generators}\label{sec:paths}

\subsection{The path theorem}

For positive integers $p,q$ put
\[
 T_{p,q}=\lambda u_1\ldots u_{p-1}\,t\,v_1\ldots v_q.\,
     u_1\cdots u_{p-1}v_1\cdots v_q(t v_1\cdots v_q).
\]
For $p=1$ the left part of the body starts with $v_1$. The letters
are these terms and $I$, all in normal form. They label transitions
between positive integer states according to
\[
 p\xrightarrow{\ T_{p,q}\ }p-1+q
       \quad(p,q\ge1),\qquad
 p\xrightarrow{\ I\ }p-1\quad(p\ge2).
\]
A \emph{word} is the list of letters on a finite path from $1$
back to $1$. It may be empty. We use $U V$ for concatenation,
$|U|$ for length and $Z U$ for $Z$ applied to the letters of
$U$ in order. Put $D_q=T_{1,q}$. Every nonempty word begins with
some $D_q$.

\begin{theorem}[Path theorem]\label{thm:paths}
Words preserve fpcs, including open ones, and weak fpcs. Let $U,V,D,H$ be words.
\begin{enumerate}
\item If $Z,Z'$ are weak fpcs and $Z U x\beq Z' V x$ for fresh $x$,
      then $U=W V$ or $V=W U$ for some word $W$.
\item For every weak fpc $Z$, nonempty $D$, $s\ge1$ and fresh $x$,
      \begin{equation}\label{eq:sep}
                 Z D H x\bne x^s(Z H x).
      \end{equation}
\item For every fpc $Y$, possibly open, $Y U\beq Y V$ if and only
      if $U=V$.
\end{enumerate}
\end{theorem}

The first two assertions imply the third. Indeed, in a proposed equality
$Y U\beq Y V$ we may substitute $\delta$ for every free variable
of $Y$. This preserves $\delta Y\beq Y$ and leaves the letters
unchanged. Thus it suffices to consider closed $Y$. Every closed fpc is weak, by
iteration of its equation and confluence. If two unequal words give
equal results, write the longer as $D H$ and the shorter as $H$
by part~1. The fpc equation for $Y H$ gives
$Y D H x\beq x(Y H x)$, contrary to part~2.

\begin{proof}[Deduction of Theorems~\ref{thm:statman} and~\ref{thm:ehkp}]
For the observed separation take $D$ to be $r$ copies of
$\delta=D_1$ and $H$ empty. Since $(L^s W)x\red x^s(Wx)$,
we get the separation of the powers as well. Part~3 gives
distinctness of the right iterates, hence Statman's conjecture.

For the mixed sequences use
\[
        S=T_{2,1},\qquad SS\red
        \lambda t v_1 v_2.v_1 v_2(t v_1 v_2)=D_2 .
\]
The two kinds of operations therefore correspond to the paths
\[
      1\xrightarrow{\ D_1\ }1,\qquad
      1\xrightarrow{\ D_2\ }2
           \xrightarrow{\ S^{\sim k}\ }2\xrightarrow{\ I\ }1 .
\]
Each returns to $1$ for the first time at its end. Thus the visits
to $1$ uniquely recover the operations, including each Scott index $k$. Part~3 applies.
\end{proof}

The sign of the shift $s$ matters. For a weak fpc alone, the
question about $Z\beq Z\delta$ is the separate variation~(i)
following Conjecture~66 in \cite[Section~6]{Clocked}.

\subsection{Head steps and transfer through a word}\label{sec:transfer}

We use confluence and head standardization in their ordinary forms
\cite{Bar}. In particular, if a term reduces to $zU_1\cdots U_m$
with variable head $z$, deterministic weak head reduction reaches
$zV_1\cdots V_m$ with $V_i\red U_i$. Write $\hs$ for one weak
head step
\begin{equation}\label{eq:head}
  (\lambda z.B)\,A_1 A_2\cdots A_j
       \hs B[z:=A_1]\,A_2\cdots A_j
\end{equation}
and $\hred$ for its reflexive transitive closure. All substitutions
avoid capture. Write $\bt$ for the B\"ohm tree. For a distinguished variable
$g$, $J(A)$ denotes $J(g)[g:=A]$.

Fix a variable $x$. To \emph{observe} a term, take weak head
steps until none is possible. If the result reads $xP$, emit one
$x$ and continue with $P$. Otherwise stop. This yields infinitely
many outputs precisely when the term has tree $x^\omega$, or
equivalently when for every $n$ it reduces to $x^nP_n$ for some
$P_n$. Each step \eqref{eq:head} is
an \emph{event} in the layer indexed by the number of outputs so
far. Its \emph{record} is
\[
                   (\lambda z.B,A_1,\ldots,A_j).
\]
The width $j$ includes the argument being consumed. For the tree $x^\omega$ each layer
has finitely many events, possibly none.

\begin{lemma}[Transfer]\label{lem:pass}
Let $U=A_1\cdots A_m$ be a nonempty word. For any terms $M,x$,
\begin{equation}\label{eq:pass}
        A_1 M A_2\cdots A_m x
             \hred x(M A_2\cdots A_m x).
\end{equation}
The initial event has width $m+1$ and every subsequent event of
this segment has smaller width.
\end{lemma}

\begin{proof}
Write $A_{m+1}=x$. Just before entering $A_j$, with current
state $p$, the term is
\begin{equation}\label{eq:carry}
  A_j\cdots A_{j+p-1}\,
       \underbrace{(M A_2\cdots A_{j+p-1})}_{\text{recursive argument}}\,
       A_{j+p}\cdots A_{m+1}.
\end{equation}
Initially $p=j=1$. A letter $T_{p,q}$ consumes the next $p-1$
letters, the recursive argument and the following $q$ terms.
It passes those $q$ terms both to the left part of its body and
to the recursive argument. This gives \eqref{eq:carry} at $j+1$
and state $p-1+q$. A letter $I$ passes directly to $A_{j+1}$,
with state $p-1$. There are always enough arguments. After the
$j$th letter the state is at most $m-j+1$, since the remaining
$m-j$ transitions can each decrease it by at most one.
At $j=m+1$ the state is $1$, giving the required output.
At entry to $A_j$ for $j\le m$ the width is $m-j+2$. During
the successive contractions of its binders the width decreases
until the next entry.
\end{proof}

Suppose now $\bt(J(g))=g^\omega$ and write
$J_0(g)=J(g)$, $J_i(g)\hred gJ_{i+1}(g)$. The observation of
\begin{equation}\label{eq:generic}
                  J(A_1)A_2\cdots A_m x
\end{equation}
consists in each layer of two segments. First the \emph{generic}
head steps of $J_i(g)$ replay with $g:=A_1$ and extra arguments
$A_2,\ldots,A_m,x$. Then comes the \emph{transfer}
\eqref{eq:pass} with $M=J_{i+1}(A_1)$. This leaves exactly
the next instance of \eqref{eq:generic} below $x$.

Taking $J(g)=Zg$ proves preservation of weak fpcs. For any fpc
$Y$, use $Y A_1\beq A_1(Y A_1)$ and apply \eqref{eq:pass}
with $M=Y A_1$ to get the fpc equation for $Y U$. Also, when
$A_1=D_q$, the first generic segment followed by the first
transfer step gives
\begin{equation}\label{eq:layer}
        J(D_q)\red \lambda z_1\ldots z_q.z_1\cdots z_q R
\end{equation}
for some $R$, by contracting $D_q J_1(D_q)$.

One special case will keep the final argument in a fixed position.
For a weak fpc $B$, every event in the observation of $B\delta x$
has state $Vx$ with $V$ closed. Indeed the generic segments of $Bg$
have only $g$ free, and the transfer consists of the two steps
\[
              \delta M x\hs(\lambda f.f(M f))x\hs x(Mx)
\]
with $M$ closed. In particular the terminal argument is literally
$x$, and all earlier components of the record are closed.

\section{Head events that survive conversion}\label{sec:ranks}
Atomic clocks record the positions of head steps at each node of
a B\"ohm tree. Under reduction the lists of positions pass to
subsequences \cite[Theorem~7.2]{Bohm}. We retain the arguments
as well and use the nesting depth of L\'evy's labels
\cite[Section~2]{Levy} to find steps that survive the passage
to a subsequence.

Give each node of a term a natural number, initially zero. Write
$M{\uparrow}k$ for $M$ with its root label $i$ changed to $\max(i,k)$.
In a labelled substitution $B[z:=U]$, an occurrence of $z$ with label
$i$ is replaced by $U{\uparrow}i$. The root contraction with application
label $p$ and abstraction label $r$ is
\begin{equation}\label{eq:label}
  (\lambda^{r} z.B)\mathbin{@^{p}} U
     \ \longrightarrow\
       \big(B[z:=U{\uparrow}(r+1)]\big){\uparrow}\max(p,r+1).
\end{equation}
The \emph{rank} of the step is $r$. Erasing the labels gives ordinary
$\beta$-reduction. These rules take the maximum under concatenation of
labels and add one under either kind of bracket.

Root raising commutes with substitution. The usual composition law for
capture-avoiding substitution holds by structural induction, using
associativity and commutativity of maximum at a variable. In particular,
an existing head step can be replayed after substitution with unchanged
rank. Raising the root of the source of a head step raises the root of
the result by the same operation and leaves the rank unchanged. Conversely,
every head step after such a raising arises this way. These facts also
follow directly from \eqref{eq:label} by induction along the left
application spine.

\begin{lemma}[Bounded ranks]\label{lem:termination}
Fix $N$. Allow a weak head step of rank less than $N$, or a
move to any immediate subterm followed by raising its root by an
arbitrary natural number. Every path of these moves from a finite
labelled term is finite.
\end{lemma}

A child move discards the surrounding context. In the proof below
we will use it both to shorten an application spine and to follow a
recursive argument. Appendix~\ref{app:termination} gives a
self-contained proof of Lemma~\ref{lem:termination}.

In particular, every observation of $g^\omega$ has events of
unbounded rank. If they were bounded, following the head steps and
taking the right child at each output would give an infinite path
for some fixed $N$.

\begin{lemma}[Projection]\label{lem:match}
Start the computations with all labels zero. Two records match if
they have the same length and are componentwise $\beta$-convertible.
\begin{enumerate}
\item If $P\red Q$, every event of $Q$ has a match in the same
      layer of $P$, with each component of the record in $P$
      \emph{reducing to} its counterpart in $Q$.
\item If $Q\beq P$, there is a constant $c\ge0$ such that every
      event of $Q$ of rank $r\ge c$ has a match of rank at least
      $r-c$ in the same layer of $P$.
\end{enumerate}
In particular, part~1 applies to a finite prefix of a divergent
head computation before any output.
\end{lemma}

\begin{proof}

Use parallel reduction $\parr_N$ with the ordinary congruence rules
and the additional rule
\[
  \frac{B\parr_N B'\qquad U\parr_N U'\qquad r<N}
       {(\lambda^{r} z.B)\mathbin{@^{p}}U
          \ \parr_N\ \big(B'[z:=U'{\uparrow}(r+1)]\big)
             {\uparrow}\max(p,r+1)} .
\]
The congruence rules preserve the outer label, and variables
reduce to themselves. Raising both roots by the same
operation preserves this relation. So does simultaneous substitution
of related terms for corresponding free variables. The proof is by
induction on the parallel step, using the root property at variables
and substitution composition in the displayed rule.

Suppose $A\parr_N B$ and $A\hs A'$ with rank $r$. If the parallel
step contracts that head redex, then $r<N$ and $A'\parr_N B$.
Otherwise $B\hs B'$ with the same rank, $A'\parr_N B'$, and all
components of the two records are related by parallel reduction.
Indeed, at the head redex these are the two cases of the parallel
substitution property. The outer applications carry their arguments
along in order. At an output the parallel step has the form
$xA_1\parr_N xB_1$ with $A_1\parr_N B_1$.

Thus a source event is either skipped at rank below $N$ or matched
with the same rank and layer. Every target event is accounted for.
Indeed, consecutive skips must end by Lemma~\ref{lem:termination},
and an abstraction or a variable head with any number of arguments
is preserved by a parallel step. After erasure, every parallel
reduction is a finite ordinary reduction, by first reducing the
children and then contracting a selected root.

Propagate the labels along $P\red Q$, choosing $N$ larger than
all ranks contracted along this finite path. Each step is an
instance of $\parr_N$. Composing the correspondences and reading
them backwards proves part~1, since the labels do not affect the
choice of a head step.

For part~2, take $Q\red V\twoheadleftarrow P$ and propagate
labels from both ends. Choose $c$ at least the rank threshold $N$
for the reduction from $Q$ and at least the largest pointwise
difference of the two labellings of $V$. This difference stays
bounded by $c$ at corresponding nodes throughout the computation
from $V$. All label operations in substitution and \eqref{eq:label}
use only maxima and addition of one, both preserving this bound.
An event of rank $r\ge c$ reaches $V$ from $Q$ with rank $r$, has
rank at least $r-c$ in the other labelling of $V$, and lifts back
to $P$ with that rank. The records match through $V$.
\end{proof}

\begin{lemma}[Ranks of generic events]\label{lem:generic-ranks}
Let $J(g)=Zg$ for a weak fpc $Z$. Each generic event of $J(g)$
has the same rank in every computation \eqref{eq:generic} with
zero initial labels.
\end{lemma}

\begin{proof}
A generic step is unchanged in rank by substitution and by the extra
arguments. At a transfer \eqref{eq:pass}, replace the recursive
argument $M$ by a fresh variable $a$ of label zero. The whole transfer
can be performed with $a$ in place of $M$. By labelled substitution,
restoring $M$ at the end recovers precisely the actual computation.
The copy of $M$ in the next layer is $M{\uparrow}i$, where $i$ is
the final label of the head occurrence of $a$. Thus only its root
label can change. Raising that root preserves each ensuing generic
rank and propagates only to the root until the next output of the
generic term. The added arguments are untouched during the generic
segment. Induction on the layers proves the assertion.
\end{proof}

\paragraph{Parallel reduction without labels.}
We record one further fact for the constructions below. Write
$\parr$ for parallel reduction with labels and the rank restriction
erased. Define $P^*$ recursively by developing the children and
contracting the root when it was originally a redex. The triangle
property
\begin{equation}\label{eq:triangle}
                       P\parr Q\ \Longrightarrow\ Q\parr P^*
\end{equation}
follows by induction on the parallel step, using parallel substitution
for a root contraction. If an original root redex was left intact,
contract it in the step out of $Q$. Hence $\parr$ has the diamond
property. In particular, if $A\red P$ and $A\parr A'$, repeated
diamonds give $A'\red V$ with $P\parr V$, whence
\begin{equation}\label{eq:triangle-strip}
                       A'\red P^* .
\end{equation}

\section{Recovering a word from a head record}\label{sec:inversion}

A record may display a letter only \emph{after} the substitution of
$D_r$ for $g$. To change the word supplied to an observation we
need to know which arguments depend on this substitution.

\begin{lemma}[Inversion]\label{lem:inv}
Let $C(g),E_1(g),\ldots,E_\ell(g)$ have at most $g$ free, where
$\ell\ge1$, and suppose
\begin{equation}\label{eq:gen-tree}
          \bt(C(g)E_1(g)\cdots E_\ell(g))=g^\omega .
\end{equation}
Suppose further that
\[
 C(D_r)\red \lambda z_1\ldots z_p.z_1\cdots z_p R,\qquad
 E_i(D_r)\beq F_i\quad(1\le i\le\ell),
\]
where $F_1,\ldots,F_\ell$ label a path starting at $p$, with any
endpoint.
\begin{enumerate}
\item The last letter is $F_\ell=D_r$. In particular the path
      reaches state $1$ just before this letter.
\item If $C(D_r)$ is a weak fpc and $p=1$, then
      \[
      \begin{gathered}
          \bt(C(g))=\lambda z.z^\omega,\qquad
          E_i(g)\red F_i\quad(i<\ell),\\
          E_\ell(g)\red g\quad\text{or}\quad
          E_\ell(g)\red\lambda a.g a .
      \end{gathered}
      \]
\end{enumerate}
\end{lemma}

\subsection{A temporary replacement}

Call an occurrence of $gP_1\cdots P_j$ with $j\ge2$ a \emph{block},
where $g$ is the distinguished free variable. In any reduct of the
term in \eqref{eq:gen-tree}, we may replace disjoint blocks by
arbitrary terms and the tree will still be $g^\omega$. The new
terms may use variables bound at the site of replacement. Indeed,
even after substitutions for these bound variables, a block has
head $g$ with at least two arguments. If a copy of it were reached
on the head spine, the computation would expose at least two
arguments of $g$. Until such a visit, head steps and outputs replay
unchanged outside the copies. The prescribed tree excludes a first
visit, which proves the claim.

We now describe what a single argument $E(g)$ can look like when
$E(D_r)\beq F$ for a letter $F$. After some $\beta$-steps and
then replacements of disjoint blocks it can be put in one of the
forms
\begin{equation}\label{eq:forms}
        F,\qquad g,\qquad \lambda a.g a,\qquad
        \lambda a.g(\lambda b.R').
\end{equation}
The last three alternatives require $F=D_r$. We keep track of all
replaced positions.

To prove this, take the head normal form of $E(g)$, allowing
head reduction under its initial abstractions. It exists because
$E(D_r)$ has a normal form. Indeed, an infinite head computation
before reaching a variable head would persist under substitution.
If the head is a local variable, specialization preserves the
initial binders, head variable and arity. They must agree with $F$.
The arguments to be recovered are now trees of variables and
applications only. For such a target, take the head normal form
again. A local variable head agrees with the target and we recurse
on its arguments. A head $g$ must have at least two arguments, since
$D_r$ and $D_r P$ both expose abstractions. In that case replace
the block by the target subtree. This recursion terminates on the
finite target.

It remains to treat a head $g$ at the top, under $t$ binders. With
at least two arguments, replace the entire block by the body of $F$
after its first $t$ binders. Specialization preserves at least $t$
binders. With no argument, the specialized form is $D_r$ under $t$
extra binders, so $t=0$ and $F=D_r$, as every binder of a letter
is used.

With one argument, say $gQ$, the specialization has $t+r$ initial
binders, its head is binder number $t+1$ from the left, and it has
$r$ head arguments. This excludes $I$. It also excludes $T_{h,q}$
for $h>1$, whose head is the first binder and whose arity is one
less than the number of binders. We obtain $t=1$ and $F=D_r$.
Writing $a$ for the outer binder and comparing the final argument
gives, for fresh $v_1,\ldots,v_r$,
\[
        Q[g:=D_r]\,v_1\cdots v_r\beq a v_1\cdots v_r .
\]
Take weak head steps in $Q$ alone. An abstraction gives the fourth
form in \eqref{eq:forms}. A head $a$ must be bare by comparison of
arities. A head $g$ with no arguments leaves an abstraction after
specialization and supply of the $r$ variables. With one argument
it gives head $v_1$. In the remaining case replace the block by
$a$. This proves \eqref{eq:forms}.

\subsection{The last argument}

Consider the head normal form of $C(g)$. If its head were $g$ with
at least two arguments, supplying the $E_i(g)$ would leave either
an abstraction or a head $g$ with at least two arguments. A bare
$g$ under any binders specializes to a term whose head is the
second binder of $D_r$, whereas the prescribed head of $C(D_r)$
is the first binder. If the head is $gQ$, that same comparison
requires no binder outside $gQ$. Then supplying even one $E_i(g)$
gives too many arguments to $g$. Thus the head is locally bound.
It follows that $C(g)$ reduces to an abstraction with $p$ initial
binders. By the variable argument analysis above, we may further
reduce and temporarily replace blocks to obtain
\[
                      \lambda z_1\ldots z_p.z_1\cdots z_p R_0 .
\]
Only the first $p-1$ head arguments have been treated. We leave the
last one untouched.

Give the $E_i(g)$ the temporary forms \eqref{eq:forms} as well.
All replacements together preserve \eqref{eq:gen-tree}. Thus
$\ell\ge p$, since otherwise the outer abstraction is undersupplied.
After the first $p$ arguments have been supplied, the computation
has the arrangement \eqref{eq:carry}, with the temporary arguments
in place of the letters, and the appropriate instance of $R_0$
as recursive argument. At entry to position $i$ there are
$\ell-i+1$ arguments on the stack. Each ordinary letter follows
its transition, without calling the recursive argument. Indeed a
$T_{h,q}$ with too few arguments would leave an abstraction, and
an $I$ is entered only with $h\ge2$ positions still available.
Thus some position must have a nonconstant form, since at the
last position there is just one argument, too few for any $T_{h,q}$
and too few positions to enter $I$.

At the first such position the exposed head is $g$ with
$\ell-i+1$ arguments. Hence $i=\ell$. The fourth form in
\eqref{eq:forms} would give an abstraction as the sole argument
of $g$, contradicting \eqref{eq:gen-tree}. So the temporary list is
\begin{equation}\label{eq:last}
        F_1,\ldots,F_{\ell-1},\,h,\qquad
        h=g\ \text{or}\ h=\lambda a.g a .
\end{equation}
In particular $F_\ell=D_r$, proving part~1 of Lemma~\ref{lem:inv}.

\subsection{Removing the replacements}

Assume now the hypotheses of part~2. The list
$W=F_1\cdots F_{\ell-1}$ is a word by part~1. Keep the temporary
arguments \eqref{eq:last} but use the original $C(g)$. Thus
$\bt(C(g)W h)=g^\omega$. We saw that $C(g)\red\lambda z.J$.
Observe $J$ under this binder, treating $z$ as a fresh variable.
After $g:=D_r$ its tree is $z^\omega$. If the generic observation
deviates, the first deviation must be a head $g$ with at least two
arguments. Indeed, divergence, an abstraction or an incorrect
variable head other than $g$ would persist on specialization, and
$g$ with zero or one argument would produce an abstraction.
Hence for some $j$,
\[
 C(g)\red\lambda z.z^j(gU_1\cdots U_b),\qquad b\ge2 .
\]
Replace this block by $\Omega=(\lambda u.uu)(\lambda u.uu)$.
Supplying $W$ and $h$ now gives just $j$ successive $g$'s and
a divergent tail, by repeated use of \eqref{eq:pass} and
$hT\red gT$. The same calculation for empty $W$ is immediate.
This contradicts preservation of \eqref{eq:gen-tree}. We conclude
$\bt(C(g))=\lambda z.z^\omega$.

It remains to show that the arguments in \eqref{eq:last} were
obtained by reduction alone. We claim that replacing any one
subterm of a letter of $W$ or of $h$ by $\Omega$ prevents the
second output of $g$. In the computation of $C(g)W h$, mark one subterm
occurrence in the list. Carry the mark with substitution, copying
or erasing it with its subterm. A mark on a variable being replaced
goes on the whole term substituted for that occurrence. Replacing
the marked subterm initially by $\Omega$ reproduces the computation
until the first time a marked copy lies on the current left spine,
at which point it diverges. This follows step by step, since before
then all marks are in arguments or in the body of the contracted
abstraction.

In fact such a copy reaches the spine within the first two layers.
Write $W=A_1\cdots A_m$ and $A_{m+1}=h$. Use \eqref{eq:carry}
with the observer of the weak tree of $C(g)$ chosen distinct from $g$.
\begin{itemize}
\item Every letter is entered in the first transfer and consumes
      all its binders. For $I$ this accounts also for the body.
      In $T_{p,q}$ the application joining the two parts of the
      body and every application in $u_1\cdots u_{p-1}v_1\cdots v_q$
      lie on the spine after these contractions. Each variable
      occurrence in this left part supplies one of the subsequent
      letters or $h$, each reached in turn.
\item In $t v_1\cdots v_q$, the occurrence of $t$ and all the
      applications are prefixes of the accumulated recursive
      argument. They lie on the spine at the start of the next
      layer. At the $j$th letter $T_{p,q}$ both occurrences of
      $v_i$ receive $A_{j+p+i-1}$. The left copy is visited in
      this transfer. The right copy is appended to the recursive
      argument. Later letters only append further arguments, so
      this copy retains its position until the next transfer,
      which visits it in turn.
\item For $h$ itself, the head $g$ is used at the first output.
      With $h=\lambda a.g a$ the binder and body are also used,
      and the argument $a$ becomes the entire next call. This
      covers the case of empty $W$ too.
\end{itemize}
Here the generic segments simply replay, so even when the first
letter is copied inside a generic term the displayed head copy is
available. If an earlier copy is encountered, the divergence after
replacement is earlier still.

If any position in \eqref{eq:last} came from a block, we could have
replaced that block by $\Omega$ and made all other replacements
as before. The tree would have remained $g^\omega$, contradicting
the preceding argument. Thus \eqref{eq:last} is obtained by
$\beta$-steps alone. This proves Lemma~\ref{lem:inv}.\qed

\subsection{Comparing different starting points}

\begin{proof}[Proof of Theorem~\ref{thm:paths}, part~1]
Let $U=A_1\cdots A_m$, $V=B_1\cdots B_n$, with $m\ge n\ge1$.
The case $n=0$ is immediate. Suppose $Z U x\beq Z' V x$.
The observation of $Zg$ has unbounded ranks by
Lemma~\ref{lem:termination}. Choose a generic event of sufficiently
high rank, replay it in $Z U x$ by Lemma~\ref{lem:generic-ranks},
and match it in $Z' V x$ by Lemma~\ref{lem:match}.

Write $J(g)$ for the chosen generic state. Its replay
$J(A_1)A_2\cdots A_m x$ has width at least $m+1$, since a generic
event consumes at least one argument. In a transfer on the other
side the width is at most $n+1$, with equality only at entry.
Thus if $m=n$, whether the match is generic or at transfer entry,
the last $n$ arguments give
\[
                     (A_2,\ldots,A_m)=(B_2,\ldots,B_n)
\]
as lists, since the letters are normal. The first letters also
agree. Each letter determines the change of state, $q-1$ for
$T_{p,q}$ and $-1$ for $I$, and the total change is zero.
This determines the index of the initial $D_q$.

If $m>n$, the match must be generic. Put $\ell=m-n$. Matching the
last $n$ arguments again gives agreement of $A_{\ell+2},\ldots,A_m$
with $B_2,\ldots,B_n$. Before specialization, the short side's
generic state has a decomposition $C(g)E_1(g)\cdots E_\ell(g)$,
obtained by splitting off its last $\ell$ arguments. Such a split
is available because substitution at a generic head redex preserves
its spine. Matching the remaining components gives
\[
       C(B_1)\beq J(A_1),\qquad E_i(B_1)\beq A_{i+1}
                   \quad(1\le i\le\ell).
\]
If $A_1=D_p$, then $C(B_1)$ has the reduct shape
\eqref{eq:layer} by confluence. The letters
$A_2,\ldots,A_{\ell+1}$ label a path starting at $p$.
Lemma~\ref{lem:inv} gives $A_{\ell+1}=B_1$.
The path reaches $1$ immediately before this letter, so
$A_1\cdots A_\ell$ is a word and $U=(A_1\cdots A_\ell)V$.
\end{proof}

\section{Inserting a word before a common suffix}\label{sec:cuts}

We prove \eqref{eq:sep}. Assume to the contrary that
$Z D H x\beq x^s(Z H x)$ for a weak fpc $Z$, a nonempty word
$D$ and $s\ge1$. Applying $T(x)\mapsto T(\delta)x$ to both sides
preserves the equation with $H$ replaced by $H\delta$, since
$\delta A x\red x(A x)$. We may thus take $H$ to be a word
ending in a separate letter $\delta$. Write
\begin{equation}\label{eq:pair}
                Q=Z D H x,\qquad P=Z H x,\qquad Q\beq x^s P .
\end{equation}
All event states in $P,Q$ have the form $Vx$ with $V$ closed,
by the last observation of Section~\ref{sec:transfer}.

For $k\ge0$ let $D^k H$ denote $k$ copies of $D$ followed by $H$,
and put $m_k=k|D|+|H|$. A \emph{cut of depth $k$} at an event
is a literal decomposition of its state
\begin{equation}\label{eq:cut}
      C F_1\cdots F_{m_k} x,\qquad
      C\text{ a weak fpc},\qquad
      F_i\text{ closed},\quad F_i\beq A_i ,
      \quad A_1\cdots A_{m_k}=D^k H .
\end{equation}
Even depth zero requires the whole suffix $H$. The cut is taken
on the current application spine. The prefix $C$ may be just the
head abstraction. Matching records in $P,Q$ have the same possible
cut depths, since corresponding prefixes are convertible and
closed, and the final $x$ is fixed.

We will find events of arbitrarily high rank in $Q$ admitting a
cut of some depth $k$ and preceded only by cuts of depth at most
$k+1$. A match in $P$ will let us insert a new copy of $D$ before
$H$ in an earlier layer of $Q$. Two insertions suffice.

\subsection{Freezing a recursive argument}

We need to bound cuts in a segment of the computation through which
the next recursive call passes unevaluated. The following finite
approximation is useful. Recall $\Omega=(\lambda u.uu)(\lambda u.uu)$
and set
\[
       B_0=\lambda f.\Omega,\qquad B_{n+1}=\lambda f.f(B_n f).
\]
For every word $U$, $B_n U x$ gives exactly $n$ successive $x$'s
and then diverges. This follows from \eqref{eq:pass} at each
successor and from the head loop of $\Omega$ at zero.

\begin{lemma}[Truncation]\label{lem:trunc}
Let $C$ be a weak fpc. If $C\vec U\red F$ for a finite
$\beta$-normal form $F$, then $B_n\vec U\red F$ for some $n$.
The arguments may be open.
\end{lemma}

\begin{proof}
We give a finite evaluation argument for this instance of
continuity. Use a stack of arguments to read a normal form. An
application pushes its argument and continues with the function.
An abstraction with a nonempty stack takes the first argument by
substitution. With an empty stack, retain the abstraction and read
the body. At a variable head, retain it and read each stacked argument
recursively with empty stack. By standardization this gives a finite
derivation whenever a normal form exists. Count one unit of height
for each rule, including a push, and take the maximum over children.

For terms $M,M'$ write $M\preceq_n M'$ for the relation generated by
identity on variables, compatibility with application and abstraction,
and the rule
\[
 \frac{A\preceq_n A'\qquad j\ge n \qquad
        \FV(G(g))\subseteq\{g\}\qquad \bt(G(g))=g^\omega}
      {G(A)\preceq_n B_j A'} .
\]
This relation is preserved by simultaneous substitution of related
terms, by induction on its derivation. In the extra rule only $A,A'$
are affected by the substitution. Decreasing $n$ preserves the
relation.

Suppose a term and stack give $F$ by a derivation of height at most
$n$. Replace the term and each stack entry by a term related to it
on the right by $\preceq_n$. We claim that applying the new term to
the new stack still gives a term reducing to $F$.
We prove this by induction on $n$. The compatibility cases follow the
evaluation rules, using the substitution property at a binding.
At a variable head, apply the induction hypothesis to each argument.
For the extra rule write $G(g)\hred gG_1(g)$. Replaying this
head segment in the stack evaluation of $G(A)$ gives a subderivation
with control $A$ and argument $G_1(A)$ on top of the original stack.
Indeed each weak head step is simulated by pushing the arguments
on its spine and consuming the first one, leaving the others on the
stack. At least one push was needed for the extra argument, even
when the generic head segment was empty.
On the other side
\[
                 B_j A'\red A'(B_{j-1}A').
\]
Since $\bt(G_1(g))=g^\omega$ and $j-1\ge n-1$, the new stack entries
are related at $n-1$. The induction hypothesis applies.

Finally, reduce $C$ to $\lambda g.G(g)$ with $\bt(G(g))=g^\omega$.
With the original arguments this abstraction still gives $F$.
Take $n$ to be the evaluation height. We may replace the abstraction
by $\lambda g.B_n g$ by the rule above with $A=A'=g$. This last
abstraction reduces to $B_n$ because $B_n$ is itself an abstraction.
Confluence gives $B_n\vec U\red F$.
\end{proof}

\begin{lemma}[Open cut bound]\label{lem:cut}
In an event state with a cut of depth $k$, replace disjoint
occurrences of a closed term $A$ by a fresh variable $a$.
Suppose the resulting $S(a)$ still has a head redex and
\begin{equation}\label{eq:test}
       S(a)\red x^b(a G_1\cdots G_q x),\qquad b\ge0,
\end{equation}
where $G_1,\ldots,G_q$ label a path ending at $1$. Then $m_k\le q$.
\end{lemma}

\begin{proof}
Write the cut as in \eqref{eq:cut}, with $m=m_k$. We may assume
$m>0$, since the bound is immediate for $m=0$. Each hole is
inside $C$ or inside an $F_i$, possibly the whole component.
Indeed replacing an application across a boundary of the cut
would put $a$ at the head. Give the holes in $C$ and those in the
$F_i$ two different names and replay \eqref{eq:test}. This changes
no redex. Exactly one name occurs in the result, as the $G_i$ are
closed. Fill back the other group with $A$ and call the remaining
name $a$.

Suppose first that the surviving name comes from the $F_i$.
The original $C$ is now intact, and the target in \eqref{eq:test}
is a finite normal form. By Lemma~\ref{lem:trunc} we can replace $C$
by $B_n$ for some $n$ and still reach this target. Filling back $A$
and using $F_i\beq A_i$ gives
\[
 B_n D^k H x\beq x^b(A G_1\cdots G_q x)\beq C D^k H x .
\]
The left side has a divergent tail after $n$ outputs, whereas
the right side has tree $x^\omega$.

The remaining holes must therefore be in $C$, giving $C'(a)$
with $C'(A)=C$. We have
\begin{equation}\label{eq:inside}
 C'(a)A_1\cdots A_m x\beq x^b(aG_1\cdots G_q x).
\end{equation}
Observe $C'(a)y$ for fresh $y$. Until a first head occurrence of
$a$, the steps replay after filling with $A$, so the only outputs
are unary $y$'s and no layer can diverge. If the observation never
reached $a$ as head, substituting $A_1$ for $y$ and appending
$A_2,\ldots,A_m,x$ would give tree $x^\omega$ by transfer,
contrary to \eqref{eq:inside}. Hence
\[
                  C'(a)y\red y^j(a U_1\cdots U_t)
\]
for some $j$ and $t\ge1$. Indeed, if $t=0$, the closed $A$ alone
would have to produce the free head $y$. After $y:=A_1$ and supply
of the remaining arguments, the $j$ transfers give
\[
 C'(a)A_1\cdots A_m x\red
       x^j\bigl(a U_1'\cdots U_t' A_2\cdots A_m x\bigr),
 \qquad U_i'=U_i[y:=A_1].
\]
Comparing variable heads and arities with \eqref{eq:inside} gives
$j=b$ and $t+m=q+1$, as required.
\end{proof}

\subsection{High ranks close to the largest cut}

\begin{proposition}\label{prop:peak}
For every $N$ there are an event $e$ of $Q$ of rank at least $N$
and a $k\ge0$ such that $e$ admits a cut of depth $k$ and every
cut at or before $e$ has depth at most $k+1$.
\end{proposition}

\begin{proof}
Follow a labelled subterm, the \emph{focus}, in the actual
observation of $Q$. Suppressing labels, maintain the form
\begin{equation}\label{eq:focus}
  \underbrace{J(F_1)}_{\text{focus}}\, F_2\cdots F_m x,\qquad
  A_1\cdots A_m=D^h H,\quad h\ge1,\quad F_i\beq A_i .
\end{equation}
The $F_i$ are closed, $\FV(J(g))\subseteq\{g\}$ and
$\bt(J(g))=g^\omega$. All cuts at events already passed have
depth at most $h$. Initially take $h=1$, $J(g)=Zg$ and $F_i=A_i$.

\paragraph{A generic head step is available.}
The next actual event $e$ is a step of the focus. A cut of depth
$h-1$ is available, by splitting after the first copy of $D$.
Indeed the prefix ending there is closed and weak, by
\eqref{eq:generic} applied to $D$ and conversion of the $F_i$.

If a cut deeper than $h$ is available, take one of greatest depth
$h'$ and reset \eqref{eq:focus} before making the step. For this
cut $C F'_1\cdots F'_{m_{h'}}x$, use $J(g)=Cg$, $h=h'$ and the
new list of arguments. The new focus $C F'_1$ is a strict left
subterm of the old one, since the new list is longer. This generic
term $Cg$ has a head step because $C$ is closed and weak, and the
actual event is still $e$.

With the current value of $h$ we now select and execute the event.
Taking the corresponding step in $J(g)$ restores \eqref{eq:focus}.
The event admits a cut of depth $h-1$ and all cuts so far have
depth at most $h$. Thus it satisfies the cut conditions in the
proposition with $k=h-1$.

\paragraph{The generic head is exposed.}
In this case $J(g)=gJ'(g)$, with $\bt(J'(g))=g^\omega$.
Put $A=J'(F_1)$. The focus is $F_1 A$. Freeze the right child
$A$ by replacing it with a fresh $a$. The open state has the
normal form
\begin{equation}\label{eq:frozen}
                 F_1 a F_2\cdots F_m x\red x(a A_2\cdots A_m x),
\end{equation}
by normalizing the $F_i$ and using \eqref{eq:pass}. Head
standardization gives two segments
\[
 F_1 a F_2\cdots F_m x\hred xR,\qquad
 R\hred a F'_2\cdots F'_m X,\qquad F'_i\red A_i,\quad X\red x .
\]
Filling $a$ with $A$ at every intermediate state recovers the
actual observation, with one output between the segments. The
free occurrences of $a$ specify disjoint copies of $A$ even
after duplication. Pass over these events without selecting them.
Before each step the open state has a head redex and the normal
form in \eqref{eq:frozen}, or that form with the first $x$ removed.
The path $A_2\cdots A_m$ ends at $1$, so Lemma~\ref{lem:cut} gives
\[
          m_i\le m-1=m_h-1
\]
for every cut of depth $i$ at these events. In particular $i<h$.

At the second endpoint the restored $A$ is a closed application,
since $J'(g)$ has tree $g^\omega$. Thus there is a next head step.
The fixed last argument property of $Q$ gives $X[A/a]=x$ literally
and shows that all $F'_i[A/a]$ are closed. Each reduces to $A_i$.
We can therefore continue with $J'$ in place of $J$, the same
$F_1$ and $h$, and the new remaining arguments.

\paragraph{The path through the foci.}
The two cases always return to \eqref{eq:focus}. In the first case
the focus moves through zero or more left children, then takes the
selected head step at its actual rank. In the second case it passes
directly from $F_1 A$ to its right child $A$ with a possible raising
of the root. Indeed give the frozen variable $a$ label zero.
Labelled substitution recovers the actual segments and the final
head occurrence of $a$, of label $j$ say, becomes exactly
$A{\uparrow}j$. Only this head copy determines the next focus.
Other copies may remain in the arguments. Every iteration makes
at least one move on the focus. If all selected ranks were below
$N$, this would contradict
Lemma~\ref{lem:termination}.
\end{proof}

\subsection{Two insertions}

\begin{proof}[Proof of Theorem~\ref{thm:paths}, part~2]
Let $c$ be the constant of Lemma~\ref{lem:match} for
$Q\beq x^s P$. Consider any event of $Q$ in layer $t$, of rank
$r\ge c$, admitting a cut of depth $k$. Matching gives $t\ge s$,
as the first $s$ layers of $x^s P$ contain no events. The match
is an event $b$ of $P$ in layer $t-s$, of rank at least $r-c$,
with a cut of the same depth.

Write $H=B_1\cdots B_n$. The event $b$ is generic for $Zg$.
If it were in a transfer through $H$, freeze its recursive argument
at entry as in \eqref{eq:pass}. The open computation has normal
form $x(a B_2\cdots B_n x)$, and each open state before a transfer
step still has a head redex. Lemma~\ref{lem:cut} would give
$m_k\le n-1$, impossible since $m_k\ge n$.

At $b$ the generic state, before specializing $g$ to $B_1$, has
a decomposition
\[
                   C(g)E_1(g)\cdots E_\ell(g),
                   \qquad \ell=k|D|+1 .
\]
Indeed the state after specialization already ends in the extra
arguments $B_2,\ldots,B_n,x$. Splitting the cut immediately before
its $m_k$ letters therefore takes precisely $\ell$ arguments from
the generic spine. Its prefix $C(B_1)$ is a weak fpc, and the
$E_i(B_1)$ are componentwise convertible to the list $D^k B_1$.
This is a path starting at $1$, so part~2 of Lemma~\ref{lem:inv}
applies.

Replay this very generic event in $Q$ instead. Write $D=A_1\cdots A_d$.
Then $C(A_1)$ is closed and weak. The first $\ell-1$ arguments
still reduce to $D^k$, while $E_\ell(A_1)$ reduces to $A_1$.
Indeed $\lambda a.A_1 a\red A_1$ by $\beta$ alone, since $A_1$
is an abstraction. Appending $A_2,\ldots,A_d$ and $H$ now gives
a cut for $D^{k+1}H$. By Lemma~\ref{lem:generic-ranks} the event
has the rank of $b$. Writing each event as a triple
\emph{(layer, rank lower bound, cut depth)}, we have proved
\[
  \underbrace{(t,r,k)}_{Q}
   \xrightarrow{\ \text{match}\ }
  \underbrace{(t-s,r-c,k)}_{P}
   \xrightarrow{\ \text{replay}\ }
  \underbrace{(t-s,r-c,k+1)}_{Q}.
\]
Start with the event and cut of Proposition~\ref{prop:peak} for
$N=2c$. Applying the implication twice produces a cut of depth
$k+2$ in layer $t-2s$, strictly earlier since $s>0$. This
contradicts the bound $k+1$ of the proposition.
\end{proof}

\section{Common predecessors}\label{sec:fibres}

For the rest of the paper write $X\langle u\rangle$ for the result
of performing a list $u$ of the operations of
Theorem~\ref{thm:ehkp} on $X$, in order, leaving each $SS$
unreduced. Write $\bar u$ for the path word obtained by replacing
each such $SS$ by $D_2$. Thus $X\langle u\rangle\red X\bar u$.

Polonsky's proof of noninjectivity for individual generating vectors
uses parameters in a Turing fixed-point combinator
\cite[Propositions~3.2 and~3.5]{Polonsky}. Here a single family of
parameters works simultaneously for all nonempty lists, and we can
describe all equalities among the resulting terms.

Set
\[
\begin{aligned}
   C_0&=\lambda u a f.f(u u a f),& B&=C_0 C_0 I,\\
   m_P(f)&=f I I I(\lambda z.I)P,& \widehat f&=\lambda z.f z,\\
   R_P(f)&=C_0 C_0\,m_P(f)\,\widehat f,& Z_P&=\lambda x.R_P(x).
\end{aligned}
\]
Binders are chosen fresh for $P$ and for the terms inserted in
these expressions. The template $Z_{\Box}$ has exactly one hole.

\begin{theorem}\label{thm:fibres}
The terms $B,Z_P$ are fpcs, with $B$ closed and $Z_P$ closed
whenever $P$ is. For every parameter $P$,
\[
         Z_P\bne B\langle u\rangle\quad\text{for every }u,
 \qquad Z_P\langle u\rangle\beq B\langle u\rangle
                      \quad\text{for }u\ne\epsilon .
\]
For arbitrary parameters $P,Q$ and operation lists $u,v$,
\[
 Z_P\langle u\rangle\beq Z_Q\langle v\rangle
   \quad\Longleftrightarrow\quad
   u=v\ \text{ and }\ (u\ne\epsilon\ \text{or}\ P\beq Q),
\]
where $\epsilon$ denotes the empty list.
\end{theorem}

\begin{proof}
Directly $B f\hred f(B f)$ and
\begin{equation}\label{eq:rf}
   Z_P f\hs R_P(f)\hred \widehat f(R_P(f))\hs f(R_P(f)).
\end{equation}
For $D=D_1$ or $D_2$ we have $D I I I\red I$, so
$m_P(D)\red I$. Also $\widehat D\red D$, since $D$ is an
abstraction. Consequently $Z_P D\red B D$. This proves the
asserted coincidence for all nonempty lists.

We prove that the parameter is recoverable before the first
operation. Take $x$ fresh for both parameters. In every layer of
$R_P(x)$ the head steps in \eqref{eq:rf} have widths $3,2,1,1$,
in that order. Only the first has width three. Also
\begin{equation}\label{eq:rf-cofinal}
       \bigl(x^n R_P(x)\bigr)^*\red x^{n+1} R_{P^*}(x).
\end{equation}
Indeed, apart from redexes in $P$, only $C_0 C_0$ is initially a
redex. After developing these, finish the head steps in
\eqref{eq:rf}. It follows that every reduct of $R_P(x)$ reduces
further to $x^n R_{P'}(x)$ for some $n$ and $P\red P'$.
To see this, start at $n=0$, $P'=P$. For each additional step out
of the reduct, use \eqref{eq:triangle-strip} to reach the complete
development of the current target, then \eqref{eq:rf-cofinal}
to advance one layer.

If $Z_P\beq Z_Q$, take a common reduct of $R_P(x)$ and $R_Q(x)$
and extend it on the $P$ side as above. We get
$R_Q(x)\red x^n R_{P'}(x)$. By part~1 of Lemma~\ref{lem:match}
the first event in layer $n$ of the target lifts to the unique
width-three event in layer $n$ of the source. Comparing the second
arguments gives $m_Q(x)\red m_{P'}(x)$, hence $Q\red P'$ since
the head $x$ is a variable. This proves $P\beq Q$. The converse
follows by congruence.

Finally, for any path word $U$, the only initial redex of $B U x$
is again $C_0 C_0$. By unfolding $B$ and using \eqref{eq:pass}
when $U$ is nonempty,
\[
                  (B U x)^*\red x(B U x).
\]
The same argument as for \eqref{eq:rf-cofinal} shows that every
reduct of $B U x$ reduces further to some $x^n(B U x)$.
If $Z_P\beq B U$, a common reduct would give
$R_P(x)\red x^n(B U x)$. The target has an event of width
$3+|U|$ in layer $n$ with last argument $x$. In the source,
the only event of width at least three in that layer has last
argument $\widehat x$, an abstraction that cannot reduce to $x$.
This contradicts Lemma~\ref{lem:match}. Take $U=\bar u$ to obtain
the desired disjointness.

The criterion now follows by considering empty and nonempty lists.
When both are nonempty the equality reduces to
$B\langle u\rangle\beq B\langle v\rangle$, so
Theorem~\ref{thm:ehkp} gives $u=v$.
\end{proof}

\section{A recurrent generator of closed terms}\label{sec:lambda}

For the positive part of Theorem~\ref{thm:uniform} we use the
context $(\lambda z.M)\Box$. A cycle visits successive inputs
of a program, exposing one computation at a time. We then supply
a program that enumerates the required syntax.

\subsection{A cycle of generating states}

Use the Church zero and successor
\[
 Z=\lambda f x.x,\qquad J=\lambda n f x.f(n f x),\qquad
 N_0=Z,\quad N_{i+1}=J N_i .
\]
The numerals $N_i$ are left unreduced. Let $e(s,k)$ be any expression
built from the variables $s,k$ by application alone. Put $E=e(S,K)$.
Use the following templates, taking the binders fresh for $h$.
\[
\begin{aligned}
 H_0&=\lambda m r.K r(E m),\\
 \Phi(h)&=\lambda m r.h(Jm)\bigl(K r(E m)\bigr),&
 H_{i+1}&=\Phi(H_i).
\end{aligned}
\]
The expression $K r(E m)$ saves a computation in an argument that
can be discarded. In particular,
\begin{equation}\label{eq:reset}
 H_0\red Z,\qquad \Phi(Z)\red H_0,\qquad
 H_{i+1}\red H_0\red Z .
\end{equation}
The last reductions follow by induction, first reducing the inner
$H_i$ to $Z$ under the two binders of $\Phi(H_i)$.

We want each call with parameter $h$ to pass $\Phi(h)$ to the next
call. To keep the recursive term in normal form until it is applied,
we pass $S,K,J$ as parameters. Define
\[
\begin{aligned}
 G&=\lambda g s k j h.\,
     h Z\bigl(g g s k j
       (\lambda m r.h(jm)(k r(e(s,k)m)))\bigr),\\
 F&=G G S K J,\qquad M=F Z,\qquad M_i=F H_i .
\end{aligned}
\]
These are finite terms. In $M$ the sole redex is $G G$, since $G$
is in normal form. For closed $h$ the first five head steps give
\begin{equation}\label{eq:stage}
 Fh\hred h Z\bigl(F \Phi(h)\bigr).
\end{equation}
In particular $M\hred Z Z(F \Phi(Z))\red M_0$. With $h=H_i$
we get $M_i\hred H_i Z M_{i+1}\red M_{i+1}$, using
\eqref{eq:reset}. Thus we may reach any $M_i$, and each $M_i$
reduces back to $M$.

\begin{lemma}\label{lem:expose}
For every $i\ge0$,
\[
                        M\red(\lambda z.M)(E N_i).
\]
\end{lemma}

\begin{proof}
Write $T_j(r)=K r(E N_j)$. The head steps
\[
 \begin{aligned}
 H_{k+1}N_j r&\hred H_k N_{j+1}\bigl(T_j(r)\bigr),\\
 H_0 N_j r&\hred T_j(r)
 \end{aligned}
\]
give, at the chosen stage,
\[
 M_i\hred H_i Z M_{i+1}
    \hred T_i\bigl(T_{i-1}(\cdots T_0(M_{i+1})\cdots)\bigr).
\]
For $i=0$ the last term is $T_0(M_1)$. Keep the outer $T_i$.
The first argument of $K$ reduces to $M_{i+1}$ by erasing the inner
computations, then to $M$ by \eqref{eq:reset}. The term now reads
$K M(E N_i)$. Contracting $K M$ gives precisely the desired
abstraction on the left.
\end{proof}

\begin{lemma}\label{lem:recurrent}
Every $\beta$-reduct of $M$ reduces to $M$.
\end{lemma}

\begin{proof}
The reduction $M\hred Z Z(F \Phi(Z))\red M_0\red M$
starts by contracting the unique redex. Hence every parallel reduct
of $M$ reduces to $M$, since a parallel step can only leave $M$
unchanged or contract that redex.

Suppose $A\red M$ and $A\parr A'$. Repeated diamonds as in
\eqref{eq:triangle-strip} give $A'\red M^*\red M$.
Starting with $A=M$ gives the claim by induction on any reduction
out of $M$.
\end{proof}

\subsection{Directed enumeration}

We construct an applicative $E$ as above for which each closed
$\lambda$-term $N$ occurs as a reduct of some $E N_i$. The direction
of the reduction is essential. For a related treatment of decoding by
self-interpretation see Mogensen \cite[Section~3]{Mogensen}.

\paragraph{Compiling a term.}
An $\SK$-tree is an application tree with leaves $S$ and $K$,
interpreted as their displayed $\lambda$-terms. Write $|t|$ for the
interpretation of a tree $t$. For every closed $N$ there is a tree
$c(N)$ with $|c(N)|\red N$. Indeed, allow variables at the leaves and
eliminate the binders from the inside out by
\[
 [x]x=SKK,\qquad [x]a=Ka\ \ (a\text{ a leaf other than }x),\qquad
 [x](P Q)=S([x]P)([x]Q).
\]
Here the constant tree $SKK$ can itself be treated as one leaf
in later abstractions. The interpreted expression $[x]P$ reduces to $\lambda x.P$,
with the leaves on the right interpreted as well. At an application
use $S U V\red\lambda x.Ux(Vx)$ for fresh $x$, then reduce the two
children under the abstraction. The application joining the children
is left intact, even when it becomes a redex. This proves the claim
by induction.

\paragraph{Listing programs.}
Use words over the instructions $\alphS,\alphK,\alphA$ for pushing
$S$, pushing $K$ and forming an application. The last instruction
is the least significant digit. With the empty word denoted by
$\epsilon$, set
\[
 \iota(\epsilon)=0,\qquad
 \iota(w d)=3\iota(w)+\nu(d),\qquad
 (\nu(\alphS),\nu(\alphK),\nu(\alphA))=(1,2,3).
\]
Represent a word by its Scott encoding
\[
 \code{\epsilon}=\lambda z s k a.z,\qquad
 \code{w d}=C_d\code w,\qquad
 C_d=\lambda u z s k a.b_d u,\qquad
 (b_{\alphS},b_{\alphK},b_{\alphA})=(s,k,a).
\]
Here $b_d$ denotes the indicated bound variable. The following terms
implement increment with carry at the last digit.
\[
 P=\lambda p w.w(C_{\alphS}\code{\epsilon})C_{\alphK}C_{\alphA}
               (\lambda u.C_{\alphS}(p p u)),\qquad \Inc=P P .
\]
The four cases send $\epsilon$ to $\alphS$, $w\alphS$ to $w\alphK$,
$w\alphK$ to $w\alphA$, and $w\alphA$ to the successor of $w$
followed by $\alphS$. Each case is a reduction between the stated
codes, by induction on the length in the carry case. Consequently
\begin{equation}\label{eq:counter}
               N_{\iota(w)}\,\Inc\,\code{\epsilon}\red\code w .
\end{equation}
Indeed three increments take $w\alphS$ to the successor of $w$
followed by $\alphS$. Starting from $\alphS$, this gives the
case $3i+1$ from $i$ increments on $\epsilon$. The next two
increments give $3i+2$ and $3i+3$, proving \eqref{eq:counter}
by induction on $w$.

\paragraph{Running a program.}
Write
\[
\begin{aligned}
 \Push&=\lambda v t c.c v t,\\
 \Merge&=\lambda t.t\bigl(\lambda v b.b(\lambda u c.\Push(u v)c)\bigr).
\end{aligned}
\]
A stack passes its top and the rest to a continuation. In particular
\[
     \Merge(\Push\,v\,(\Push\,u\,t))\red\Push(u v)t .
\]
Use $K$ as the initial stack and set
\[
\begin{aligned}
 Q&=\lambda q w.w K
    (\lambda u.\Push\,S(q q u))
    (\lambda u.\Push\,K(q q u))
    (\lambda u.\Merge(q q u)),\\
 \Eval&=Q Q,\qquad
 A=\lambda n.\Eval(n\,\Inc\,\code{\epsilon})K .
\end{aligned}
\]
Define the postfix program $\pi(t)$ by
$\pi(S)=\alphS$, $\pi(K)=\alphK$ and
$\pi(t u)=\pi(t)\pi(u)\alphA$. For any word $w$,
\begin{equation}\label{eq:postfix}
        \Eval\,\code{w\pi(t)}\red\Push\,|t|\,(\Eval\,\code w).
\end{equation}
The leaf cases unfold $Q Q$ and select the last instruction.
For $t u$, the last instruction calls $\Merge$. Inside its argument
first use the induction hypothesis for $u$ with prefix $w\pi(t)$,
then the one for $t$ with prefix $w$. The merge forms $|t|\,|u|$
without contracting it. This proves \eqref{eq:postfix} even when
the stack contributed by $w$ is left entirely unevaluated.

\begin{proof}[Proof of Theorem~\ref{thm:uniform} for the $\lambda$-calculus]
Choose $E=|c(A)|$, with $e(s,k)$ the corresponding tree on variables.
For a closed term $N$, put $t=c(N)$ and $i=\iota(\pi(t))$.
By \eqref{eq:counter} and \eqref{eq:postfix},
\[
 E N_i\red A N_i\red\Eval\,\code{\pi(t)}K
       \red\Push\,|t|\,(\Eval\,\code{\epsilon})K\red |t|\red N .
\]
By Lemma~\ref{lem:expose} this reduction can be carried out in the
right argument of $(\lambda z.M)(E N_i)$. The root step then returns
to $M$. Lemma~\ref{lem:recurrent} gives recurrence, and every step
used for generation is also allowed in $\beta\eta$-reduction.
\end{proof}

\subsection{Exactly which arguments occur?}\label{sec:exact}

For a closed term $M$ put
\[
              \mathcal O(M)=\{A:M\red(\lambda z.M)A\}.
\]
Return to the cycle of Section~\ref{sec:lambda} for an arbitrary
applicative program $E=e(S,K)$. We use $M_E$ for its initial $M$
when we wish to specify the program.

\begin{proposition}[Exact arguments]\label{prop:exact}
For any two reducts $P,Q$ of $M_E$,
\[
          Q\red(\lambda z.P)A
              \quad\Longleftrightarrow\quad
          E N_i\red A\ \text{for some }i\ge0 .
\]
In particular,
$\mathcal O(M_E)=\bigcup_{i\ge0}\{A:E N_i\red A\}$.
\end{proposition}

\begin{proof}
If $E N_i\red A$, return from $Q$ to $M_E$ and use
Lemma~\ref{lem:expose}. Reduce the two sides of the resulting
application independently.

Conversely, prefix the given path by
$M_0\red M_E\red Q$, where $M_0=F H_0$. The first event of
$(\lambda z.P)A$ is a root contraction. Lemma~\ref{lem:match}
lifts it to a root contraction on the deterministic head path
of $M_0$. Its operator reduces to $\lambda z.P$, with $P$ closed,
and its argument reduces to $A$.

We can list the root contractions on this path. At stage $i$,
take \eqref{eq:stage}, use the head steps of
Lemma~\ref{lem:expose}, then contract each $T_j(r)$ in two head
steps, obtaining $M_{i+1}$. This describes the whole head path,
since each stage is a nonempty finite segment.
\begin{itemize}
\item In \eqref{eq:stage} the root step consumes $H_i$.
      Its operator has body $h Z(F \Phi(h))$ under $\lambda h$.
      Every reduct of this body still has head $h$.
\item When an $H_k$ consumes a continuation after a numeral $N_j$,
      its operator is a reduct of $H_k N_j\red\lambda r.r$.
      By confluence its body reduces to $r$ and so has no closed
      reduct.
\item When the second step of $T_j(r)$ consumes the argument to
      be discarded, that argument is exactly $E N_j$.
\end{itemize}
The first two possibilities are excluded by closedness of $P$.
The last gives $E N_j\red A$.
\end{proof}

Statman's RTA Problem~55 \cite{RTA55} asks which sets have the
form $\{A:Q\red P A\}$. Here is a sufficient condition with the
two terms linked by $P=\lambda z.Q$. Call a set $\mathcal A$ of
closed terms \emph{$\beta$-saturated} if it is closed under
$\beta$-conversion among closed terms. Say that a closed
$\lambda$-program $p$ enumerates a sequence $(A_i)_{i\ge0}$
if $p N_i\red A_i$ for every $i$.

\begin{corollary}\label{cor:representation}
Let $\mathcal A$ be $\beta$-saturated and either empty or the range
of a sequence enumerated by a closed $\lambda$-program. Then
$\mathcal A=\mathcal O(M)$ for a closed recurrent $M$ with at
most one initial $\beta$-redex.
\end{corollary}

\begin{proof}
For the empty set take $M=I$. Otherwise take $E=|c(p)|$,
so $E N_i\red A_i$, and use $M_E$. Proposition~\ref{prop:exact}
gives every $A_i$. It also shows that each output is closed and
convertible to some $A_i$, hence belongs to $\mathcal A$.
\end{proof}

\section{The obstruction in weak combinatory logic}\label{sec:cl}

Here $S,K,I$ are primitive symbols. We use $\to$ for the following
rules at any position of an application tree, $\red$ for their
reflexive transitive closure, and $\simeq$ for conversion.
\[
       K a b\to a,\qquad S a b c\to a c(b c),\qquad I a\to a .
\]
We allow variables. We will rule out even the generation of a
particular family of closed $S,K$-terms in a fixed context. This
also settles the basis without $I$, since its reductions are among
the ones considered here.

Our argument compares two ways of projecting the head computation
of a proposed generator. Certain events survive both projections,
and one of these will serve as an endpoint for counting earlier
events. Among the earlier ones, an event preserved by one projection
will be lost by the other.

\subsection{Finite sets of conversion classes}

A \emph{development} here contracts a set of pairwise disjoint
redexes, possibly empty. Two developments out of one term commute
by developing the residuals on either side. To check this, disjoint
steps commute and identical steps cancel. A redex strictly inside
another lies in one of the latter's arguments, since every proper
prefix of a rule's left side is unsaturated. The inner step is
transported with that argument, possibly erased by $K$ or duplicated
by $S$. The copies remain disjoint. Conversely, the outer step
retains its head symbol and takes the reduced arguments. These
cases, applied recursively in disjoint subtrees, prove the diamond
for developments and hence confluence.

Use the normal forms $P_i$ and the \emph{markers} $\Xi_i$ given by
\[
             P_0=S,\qquad P_{i+1}=K P_i,\qquad \Xi_i=K K P_i .
\]
The $P_i$ are pairwise inconvertible by confluence. Each $\Xi_i$
has precisely one redex and contracts to $K$.

Let $B$ be a finite set of conversion classes. A term is
\emph{controlled by $B$} if the class of every subterm, including the
term itself, belongs to $B$. A one-hole context is controlled by $B$
if every sibling subtree off the path to the hole is controlled
by $B$. Its depth is the length of that path. A step is controlled
by $B$ if its redex and the local contractum are both controlled.
This last condition is independent of the surrounding context.
We use the same terminology for paths of controlled steps, including
conversions with steps in either direction.

\begin{lemma}[Finite replacement]\label{lem:replace}
For each $B$ there is a finite $B'\supseteq B$ such that any two
convertible terms controlled by $B$ can be joined by a conversion
controlled by $B'$.
\end{lemma}

\begin{proof}
Choose one representative of each class in $B$. For every atom in
these classes and every application of two representatives whose
class lies in $B$, fix a conversion to the chosen representative
of its class. There are finitely many choices, since each class
contains at most one atom by confluence. Add to $B$ all subterm
classes occurring in these conversions. Replacing subtrees from the
leaves up now converts any controlled term to the representative
of its class. All steps satisfy the enlarged local bound.
\end{proof}

\begin{theorem}[Finite control]\label{thm:finite-control}
For every depth $d$ and finite $B$ only finitely many $i$ admit
a reduction
\begin{equation}\label{eq:many}
 X_i\red C_i[\Xi_i],\qquad X_i,\ C_i\text{ controlled by } B,
 \qquad \operatorname{depth}(C_i)=d .
\end{equation}
\end{theorem}

This suffices for the negative part of Theorem~\ref{thm:uniform}.
A generator and a fixed context would witness \eqref{eq:many}
for all $i$, with $B$ obtained from their finitely many subterms.
This also excludes contexts with several occurrences of the same
hole. Retain one fixed occurrence and contract all the other copies
of $\Xi_i$ to $K$, obtaining a fixed one-hole context.

We prove Theorem~\ref{thm:finite-control} by strong induction on $d$,
simultaneously for all finite $B$. Assume the theorem for every
smaller depth. Suppose \eqref{eq:many} holds for infinitely many
$i$ at depth $d$ with one finite bound. We keep $d$ fixed while
enlarging the control sets.

For each finite $B$ and term $A$ define the set of indices
\begin{align*}
 L_B(A)={}&\{i:A\simeq P_i\}\\
 &{}\cup\{i:A\red D[\Xi_i]\text{ for a context }D
             \text{ controlled by } B\text{ of depth }<d\}.
\end{align*}
An index in $L_B(A)$ is called a \emph{tag} of $A$ relative to $B$.
The exceptional set
\[
                   E_B=\bigcup_{A\ \text{controlled by }B}L_B(A)
\]
is finite. Indeed, at most $|B|$ indices enter through the first
clause, and each of the finitely many smaller depths contributes
finitely many by induction. Even for an arbitrary fixed $A$,
$L_B(A)$ is finite, as we can add all its subterm classes to $B$.
Enlarging $B$ only adds tags. For any $A\red A'$ we have
$L_B(A')\subseteq L_B(A)$.

\begin{lemma}[Persistence of a marker]\label{lem:marker}
Let $A\to A'$ be controlled by $B$ and $i\notin E_B$.
If $A\red D[\Xi_i]$ with $D$ controlled by $B$ and of depth at most
$d$, then $A'\red D'[\Xi_i]$ for a context of the same depth and with
the same control bound. In particular,
$i\in L_B(A)$ if and only if $i\in L_B(A')$.
\end{lemma}

\begin{proof}
Commute the given step through the path to $D[\Xi_i]$ by the
development diamond. At the endpoint we have a disjoint set of
residuals of the step, each with the original head symbol and
reducts of the original arguments. This follows by induction along
the path from the cases of the diamond. Contracting all these
residuals gives a reduct of $A'$.

A residual at the marker root would have an original second
argument reducing to $P_i$. A residual strictly above the marker
must contain the marker wholly in one argument, as $\Xi_i$ is itself
a redex. The corresponding original argument would reach a marker
in a controlled context of depth less than $d$. Either possibility
puts $i$ in $E_B$. There is no redex strictly inside $\Xi_i$.

Thus all residuals are in sibling subtrees. Contracting them
preserves the control bound there. Ancestors of the contractions
keep their classes and copied subtrees were already controlled.
In an $S$-step with residual arguments $a',b',c'$, the new
applications $a'c'$, $b'c'$ and $a'c'(b'c')$ have the classes of
the corresponding subterms of the \emph{original contractum}.
These classes belong to $B$ by the definition of a controlled step.
This proves the assertion about contexts. For tags, the reverse
implication follows by prefixing the step, and the first clause of
$L_B$ is invariant under conversion.
\end{proof}

Apply Lemma~\ref{lem:replace} to \eqref{eq:many}, retaining an
infinite set of indices for which the $X_i$ have the same class.
They can all be converted to one fixed source $M$ with a common
enlarged bound $B'$. Discard the finitely many indices in $E_{B'}$.
Lemma~\ref{lem:marker}, used in either direction at every step,
gives witnesses with this common source and contexts controlled
by $B'$. There are only finitely many hole positions at depth $d$
and finitely many lists of classes for the $d$ siblings. Restrict
again to an infinite set on which these data are constant. Relabel
the resulting contexts $C_i$ and write
\begin{equation}\label{eq:routes}
               M\red V_i=C_i[\Xi_i]\to R_i=C_i[K].
\end{equation}
A second application of Lemma~\ref{lem:replace}, now to the siblings,
gives a finite $B_0\supseteq B'$ controlling conversions between
every pair of $R_i$. The paths from $M$ in \eqref{eq:routes} may
each require a different bound.

\subsection{Projecting the head computation}

Write a term as an atom with its full list of arguments. If the atom
is a combinator with enough arguments, contract the corresponding
rule on the initial arguments and continue. Otherwise stop. This
deterministic head computation may be infinite. The record of an
event consists of the head symbol, the arguments consumed and the
remaining arguments in order. Fix $k\ge0$ and \emph{select} the events
leaving at most $k$ arguments unconsumed. An event carries $(B,i)$
if $i\in L_B(A)$ for some consumed argument $A$.

\begin{lemma}[Head projection]\label{lem:cl-proj}
Let $U\red V$. A finite prefix of the head computation of $U$
projects to one of $V$ by skipping some steps. Conversely, any
finite prefix on the $V$ side can be obtained this way. At a
matched step the heads and stack lengths agree and each argument
on the $U$ side reduces to its counterpart on the $V$ side.
The same alignment can be achieved at the end of any given prefix
on the $V$ side.

If the reduction is controlled by $B$ and $i\notin E_B$, no selected
event carrying $(B,i)$ is skipped. At matched events this tag is
present on both sides or absent on both.
\end{lemma}

\begin{proof}
Consider one step and mark its redex on the source side. During
the head computation the target state is obtained from the source
state by contracting disjoint marked copies. When the next head
redex is marked, contract it on the source side only. Otherwise
the marks are in the arguments, and the two states have the same
head and stack length. Perform the head step on both sides,
transporting marks with their arguments. All surviving copies are
literal copies of the original redex, since no head step enters a
proper subterm of a marked redex. A consecutive run of skipped steps
is finite, each removing one copy without duplicating any other.
This gives the stated correspondence of states, including a terminal
state, and of events. Selection agrees at matched pairs.

In the controlled case every skipped step consumes only controlled
arguments, so it cannot carry $(B,i)$. For matched steps the
corresponding arguments differ by contractions of disjoint copies
of the controlled redex. Lemma~\ref{lem:marker} preserves the tag
through each such contraction. The alignment depends only on the
contracted redex and its residuals. Composing along a fixed finite
reduction gives one order-preserving alignment for all choices of
$B$ and $i$.
\end{proof}

For an arbitrary reduction, a tag on a target event always pulls
back to its match, since $L_B$ can only shrink under reduction.
This one direction requires no control of the reduction.

\subsection{Markers force late events}

The common hole position in \eqref{eq:routes} gives one of the
following forms, with a fixed number $k$ of trailing arguments.
\[
         V_i=\Xi_i\,\vec V_i
       \qquad\text{or}\qquad
         V_i=U_i\,D_i[\Xi_i]\,\vec V_i,\qquad |\vec V_i|=k .
\]
In the second form we cut at the first right turn on the path from
the root to the hole. The context $D_i$ has depth less than $d$
and is controlled by $B_0$. Use this $k$ for selection from now on.

In the first form the first head event consumes $P_i$ and is
selected. In the second form the argument with exactly $k$ arguments
to its right is $D_i[\Xi_i]$, which has tag $i$ relative to $B_0$.
Until the first selected event all head steps leave this argument
unchanged. The first selected event, if any, must consume it. Hence
in either form the first selected event carries $(B_0,i)$ whenever
it exists.

\begin{lemma}\label{lem:late}
The selected events of $M$ carry $(B_0,i)$ for infinitely many $i$.
Given any finite prefix of the head computation of $M$, for all
but finitely many $i$ its projection to $V_i$ contains no selected
event.
\end{lemma}

\begin{proof}
If $V_i$ has a selected event, use Lemma~\ref{lem:cl-proj} to pull
back the first one. Otherwise we are in the second form. Pull
back the initial state of $V_i$ to a state of $M$. Its argument
with $k$ arguments to the right reduces to $D_i[\Xi_i]$, hence
has tag $i$. If later consumed, it yields a selected event carrying
$(B_0,i)$. If never consumed, it remains literally unchanged in
that position counted from the right. All such permanently waiting
arguments on a single head computation are the same term, by
comparing the earlier state with the later one. This term has only
finitely many tags. That proves the first assertion.

For the second assertion, a finite prefix of the head computation
of $M$ carries only finitely many tags relative to $B_0$. If its
projection contains a selected event of $V_i$, the first such event
carries $(B_0,i)$, and this tag pulls back into the given prefix.
\end{proof}

\subsection{Counting twice}

Fix one index $i_0$ in \eqref{eq:routes} and enlarge $B_0$ to $B$
controlling the path $M\red V_{i_0}\to R_{i_0}$. Choose $j\notin E_B$
and a selected event $e$ of $M$ carrying $(B,j)$, possible by
Lemma~\ref{lem:late}. Next choose $i$ so that no selected event
of $V_i$ matches any event up to and including $e$. Enlarge $B$ to $B'$ to cover $M\red V_i\to R_i$. Finally choose
$z\notin E_{B'}$ whose first occurrence as a tag $(B',z)$ on a
selected event of $M$ is strictly later than $e$. This is possible
by the same lemma and finiteness of the tags up to $e$.

For a term $A$ let $c(A)$ count selected events carrying $(B,j)$
strictly before the first selected event carrying $(B',z)$ in its
head computation. We use this count only when the latter event
exists. Consider the two routes
\[
\begin{aligned}
             M &\red V_{i_0}\to R_{i_0}\ \simeq\ R_i ,\\
             M &\red V_i\to R_i .
\end{aligned}
\]
The first route is controlled by $B$, hence also by $B'$.
By Lemma~\ref{lem:cl-proj} the two kinds of tagged events are
matched exactly, in order, through every step in either direction.
In particular $c(R_i)=c(M)$.

On the second route the first $(B',z)$ event still matches the
first such event of $M$. Every earlier $(B,j)$ event of $R_i$
pulls back to an earlier $(B,j)$ event of $M$, by the unrestricted
part of the projection. These matches are distinct and factor
through selected events of $V_i$. By the choice of $i$ they miss
$e$, which was counted in $c(M)$. Hence $c(R_i)<c(M)$. This
contradiction proves the induction step and hence
Theorem~\ref{thm:finite-control}.\qed

\clearpage
\section{Prescribing outputs on a fixed-point orbit}\label{sec:orbit}

Return to $\lambda$-terms and $\beta$-reduction. We use the family
$Z_P$ to encode all closed terms and the disjoint orbit of $B$
to prescribe a second set of outputs.

For an operation
list $u$ as in Section~\ref{sec:fibres}, write $\delta$ for the
first operation and $\sigma_k$ for the operation with argument
list $(SS),S^{\sim k},I$. Encode $u$ by the left fold
\[
 \begin{aligned}
   [u]&=\lambda d s b.t_u,& t_\epsilon&=b,\\
   t_{u\delta}&=d\,t_u,& t_{u\sigma_k}&=s\,N_k\,t_u .
 \end{aligned}
\]
Here $N_k$ is the literal iterate of Section~\ref{sec:lambda}.
There is a direct interpretation of these codes. Put
\[
        D_*=\lambda t.t\delta,\qquad
        S_*=\lambda n t.n(\lambda r.r S)(t(SS))I .
\]
Then
\begin{equation}\label{eq:fold}
                    [u]D_* S_* B\red B\langle u\rangle .
\end{equation}
Indeed, at a Scott operation reduce the preceding fold first,
then use $N_k(\lambda r.r S)A\red A S^{\sim k}$. This leaves
all occurrences of $SS$ intact.

\begin{theorem}\label{thm:orbit}
Let $(w_n)_{n\ge0}$ be any sequence of operation lists for which
there is a closed term $p$ satisfying $p N_n\red [w_n]$ for all
$n$. There is a recurrent closed term $M$ with exactly one initial
$\beta$-redex such that
\begin{enumerate}
\item every member of $\mathcal O(M)$ is a closed fpc,
\item $Z_P\in\mathcal O(M)$ for every closed $P$, and
\item for every operation list $u$,
      \[
            B\langle u\rangle\in\mathcal O(M)
                  \quad\Longleftrightarrow\quad
            u=w_n\ \text{for some }n .
      \]
\end{enumerate}
The output classes form the disjoint union
\[
 \{[A]_\beta:A\in\mathcal O(M)\}
  =\{[Z_P]_\beta:P\text{ closed}\}
    \mathbin{\dot\cup}
    \{[B\langle w_n\rangle]_\beta:n\ge0\}.
\]
In particular $M$ is a uniform universal generator with the fixed
one-hole context $(\lambda z.M)Z_{\Box}$.
\end{theorem}

\begin{proof}
Let $E_0$ be the program of Section~\ref{sec:lambda} enumerating
all closed terms and put $Q_n=E_0 N_n$. We construct a single
applicative program $E$ satisfying
\begin{equation}\label{eq:alternate}
       E N_{2n}\red Z_{Q_n},\qquad
       E N_{2n+1}\red B\langle w_n\rangle .
\end{equation}
Use the two programs $f=\lambda m.Z_{E_0 m}$ and
$g=\lambda m.p m D_* S_* B$, the latter by \eqref{eq:fold}.
For the alternation set
\[
     U=\lambda m a b.a m,\quad V=\lambda m a b.b m,\quad
     T=\lambda t.t V(\lambda m.U(Jm)).
\]
The update $T$ takes $U N_n$ to $V N_n$ and $V N_n$ to
$U N_{n+1}$. Thus $N_{2n} T(U Z)\red U N_n$ and
$N_{2n+1} T(U Z)\red V N_n$, starting with Church zero $Z$.
Compile $\lambda i.i T(U Z) f g$ by bracket abstraction
to obtain \eqref{eq:alternate}.

Take $M=M_E$. Proposition~\ref{prop:exact} gives every displayed
argument and all its reducts. In particular each closed $P$ is
a reduct of some $Q_n$, so $Z_P$ occurs. Conversely, every output
is a reduct of some $E N_i$ and therefore closed and convertible
to the corresponding term in \eqref{eq:alternate}. This exhausts
the output classes. Both families consist of fpcs and are disjoint
by Theorem~\ref{thm:fibres}. Thus a literal output $B\langle u\rangle$
must come from an odd index $2n+1$, and Theorem~\ref{thm:ehkp}
forces $u=w_n$. The sole hole of $Z_{\Box}$ supplies the input
position, and the outer contraction returns to $M$.
\end{proof}
\clearpage
\section{Formal verification}\label{sec:lean}

The proofs in Lean~4 use finite terms with de Bruijn indices starting
at zero. The one-step $\beta$ relation has the root rule and closure
under abstraction and both positions of application. The development
proves that its equivalence closure coincides with having a common
reduct. A weak fpc is closed and has, for each $n$, a reduct
$\lambda x.x^n U$. For open fpcs the fresh-variable equation uses
a shift of the original indices to reserve zero for the test variable.

Table~\ref{tab:lean} lists entry points. In \tm{EHKP} both arities
are indexed from zero, so \tm{comb} applied to $p-1,q-1$ denotes
$T_{p,q}$. The letters in a path are terms, whereas an operation list
stores either the $\delta$ operation or a Scott index at each position.
The result of executing that list keeps the literal applications $SS$.

\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.07}
\caption{Lean declarations, relative to the indicated namespaces.}\label{tab:lean}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Namespace & Declarations\\
\midrule
Theorem~\ref{thm:statman} & \tm{Statman} & \tm{separation}, \tm{distinctPowers}\\
 & & \tm{distinctIterates}, \tm{statman}\\
Theorem~\ref{thm:ehkp} & \tm{EHKP} & \tm{conjecture66}, \tm{conjecture66\_fixed}\\
Theorem~\ref{thm:paths} & \tm{EHKP} & \tm{Word.fixed\_open}, \tm{Word.weak}\\
 & & \tm{suffix\_compare}, \tm{word\_separation}\\
 & & \tm{free\_words}\\
Lemma~\ref{lem:pass} & \tm{EHKP} & \tm{Path.release}, \tm{Path.release\_cap}\\
Lemma~\ref{lem:termination} & \tm{Statman} & \tm{safe\_all}\\
Lemma~\ref{lem:match} & \tm{Statman} & \tm{Trace.pull}, \tm{Red.factor}\\
 & \tm{EHKP} & \tm{pull\_record}, \tm{rank\_match}\\
Lemma~\ref{lem:generic-ranks} & \tm{EHKP} & \tm{copy\_event}\\
Lemma~\ref{lem:inv} & \tm{EHKP} & \tm{suffix\_inversion}, \tm{weak\_inversion}\\
Lemma~\ref{lem:trunc} & \tm{Statman.Hole} & \tm{finite\_cut}\\
Lemma~\ref{lem:cut} & \tm{EHKP} & \tm{open\_bound}\\
Proposition~\ref{prop:peak} & \tm{EHKP} & \tm{Insertion.near\_peak}\\
Theorem~\ref{thm:fibres} & \tm{EHKP} & \tm{Z\_ne\_run\_B}, \tm{Z\_run}, \tm{Z\_eq\_iff}\\
 & \tm{Orbit} & \tm{common\_predecessors}\\
\addlinespace
Theorem~\ref{thm:uniform}, $\lambda$-terms & \tm{Uniform} & \tm{oneRedexGenerator}\\
 & & \tm{tlca10\_beta}, \tm{tlca10\_betaEta}\\
Section~\ref{sec:lambda}, enumeration & \tm{Uniform} & \tm{compile\_red}, \tm{Enumeration.enumerate}\\
Proposition~\ref{prop:exact} & \tm{Uniform} & \tm{exactReducts}, \tm{exactArguments}\\
Corollary~\ref{cor:representation} & \tm{Uniform} & \tm{representEnumerable}\\
Theorem~\ref{thm:uniform}, weak reduction & \tm{WeakCL} & \tm{noSK}, \tm{noSKI}, \tm{noMultiGenerator}\\
Lemma~\ref{lem:replace} & \tm{WeakCL} & \tm{finiteReplacement}\\
Theorem~\ref{thm:finite-control} & \tm{WeakCL} & \tm{finiteControl}\\
Lemma~\ref{lem:marker} & \tm{WeakCL} & \tm{Visible.project}, \tm{Rare.stable}\\
Lemmas~\ref{lem:cl-proj}--\ref{lem:late} & \tm{WeakCL} & \tm{Dev.expose}, \tm{Lower.events}, \tm{Lower.early}\\
Theorem~\ref{thm:orbit} & \tm{Orbit} & \tm{trace\_language}, \tm{trace\_generator}\\
 & & \tm{Trace.output\_classes}\\
\bottomrule
\end{tabular*}
\end{table}

In the truncation argument, \tm{finite\_cut} takes a normal form
together with a proof that the stack evaluation reads it. The latter
proof is by recursion on the required normal form, using
\tm{Statman.Hole.Reads.lam} and \tm{Statman.Hole.Reads.neut}.

For weak combinatory logic, Lean compares finite head prefixes.
In \tm{WeakCL}, \tm{Dev.expose} aligns the spines after finitely
many skipped steps. The two counts in Section~\ref{sec:cl} use
\tm{Count.bridge} for invariance and \tm{Early.drop} for strict
decrease. The declarations in Table~\ref{tab:lean} use only
propositional extensionality, classical choice and quotient soundness.
\clearpage
\appendix
\section{Termination with bounded ranks}\label{app:termination}

We prove Lemma~\ref{lem:termination}. Fix $N$ and call a term
\emph{safe} if it admits no infinite path of the stated moves. Every
subterm of a safe term is safe. Safety also passes to any root raising.
Indeed a head step from the raised term comes from the same step of
the original, and descent discards the root. This proves the assertion
by well-founded induction on the moves from the safe term. The same
argument applies to renaming free variables, since renaming neither
creates a head redex nor changes its rank.

We use the following observation throughout. If $M,U_1,\ldots,U_j$
are safe, then to prove that $M U_1\cdots U_j$ is safe it suffices to
check that every permitted head step from the full application has a
safe result. Every permitted head step of a shorter application prefix
extends to one of the full application, so its result is a subterm of
a safe term. Proceeding from short to long prefixes now also verifies
safety after each possible child move. Application labels can be
arbitrary.

Call $M$ \emph{ready} if after any renaming of free variables and any
raising of its root, applying it to any finite list of safe terms gives
a safe term. Variables are ready by the preceding observation.
Readiness is preserved by renaming, root raising, and application to a
safe term. For the last assertion, absorb the new argument into the
front of the list, using the chosen label for the new application.

\begin{lemma}\label{lem:subst}
Substituting ready terms for free variables in a safe term gives a
safe term.
\end{lemma}

\begin{proof}
Induct along the well-founded moves from the original term.
For a variable the conclusion follows from readiness, and for an
abstraction it follows from the induction hypothesis for the body,
renaming to avoid capture. In a variable-headed application the
substituted head is ready and the substituted arguments are safe by
induction. In the remaining application case a head redex is already
present. The substituted immediate subterms are safe by induction.
Every permitted head step after substitution comes from a permitted
head step before substitution, with the same rank. Its result is safe
by induction and the substitution law. This covers all moves.
\end{proof}

For $s=N,N-1,\ldots,0$, we prove that $M{\uparrow}s$ is ready for
every safe $M$. Renamings preserve safety, so it suffices to prove
safety of
\[
                      (M{\uparrow}k)\,U_1\cdots U_j
\]
for every $k\ge s$ and all safe arguments. At fixed $s$ use a second
well-founded induction on the moves from $M$, with the arguments and
$k$ arbitrary. It suffices to examine a permitted head step.

If it occurs in $M{\uparrow}k$, the corresponding step in $M$ gives
a strict successor for the second induction. Otherwise the raised term
is an abstraction consuming $U_1$ at rank $r\ge k$. Since the step is
permitted,
\[
                          s<r+1\le N .
\]
This case cannot occur at $s=N$. The outer induction gives readiness
of $U_1{\uparrow}(r+1)$. The body of the abstraction is safe, so by
Lemma~\ref{lem:subst} the substituted body is safe. Rule
\eqref{eq:label} also raises the result root to at least $r+1$.
The same outer induction makes the result ready to receive all the
remaining arguments. This proves the descending induction.

At $s=0$ every safe term is ready. Structural induction now gives
safety of all finite terms. The only application case uses readiness
of the function and safety of the argument. This proves
Lemma~\ref{lem:termination}.\qed

\end{document}